\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp bounds for the kth eigenvalue from two traces and a prescribed diagonal}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\title[Eigenvalue bounds from two traces]{Sharp bounds for the $k$th eigenvalue from two traces and a prescribed diagonal}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\subjclass[2020]{Primary 15A18, 15A42, 26D15; Secondary 11M41}
\keywords{eigenvalue bounds, Schur-Horn theorem, majorization, spectral moments, Rayleigh sums, critical zeros}
\hypersetup{pdfkeywords={eigenvalue bounds, Schur-Horn theorem, majorization, spectral moments, Rayleigh sums, critical zeros}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We determine whether the ordered eigenvalues of a Hermitian matrix
can satisfy simultaneous interval constraints when its diagonal
and a convex spectral sum are prescribed. Two spectra computed in
linear time from ordered data attain the extremes of every convex
spectral sum. This gives sharp tests for the $k$th eigenvalue
from two traces, a spectral cap and optional diagonal information.
At fixed strictly convex spectral sum, the space of feasible ordered
spectra is contractible.
For positive trace class contractions of unspecified dimension
we give closed one-sided tests for every real moment order $p>1$.
Applied to a completed automorphic $L$-function, two derivatives of
its logarithm bound the distance to the $k$th nearest zero.
\end{abstract}
\maketitle

\section{Simultaneous bounds on ordered eigenvalues}
Write $x_1\ge\cdots\ge x_n$ for the eigenvalues of a Hermitian
matrix $A$. For $\mu=\operatorname{tr}A/n$ and
$\sigma^2=\operatorname{tr}(A^2)/n-\mu^2$, the trace bounds of
Wolkowicz and Styan \cite{WS} include
\[
 \mu-\sigma\sqrt{\frac{k-1}{n-k+1}}
 \le x_k\le
 \mu+\sigma\sqrt{\frac{n-k}{k}}.
\]
Indeed for $x_k>\mu$ the first $k$ deviations have sum at least
$k(x_k-\mu)$, and Cauchy--Schwarz on each side of the split gives
the upper bound. Reflection gives the lower bound. These bounds
use no diagonal or spectral walls. We compute the sharp replacements
when both are present, including simultaneous constraints on any
number of ranks.

Prescribe the diagonal $d_1\ge\cdots\ge d_n$ up to permutation,
with partial sums $D_j$ and total $S=D_n$. If only $S$ is known,
use $d_i=S/n$. Write the desired bands as
$\ell_i\le x_i\le u_i$ with finite nonincreasing endpoints.
One may replace any lower endpoints by their suffix maxima and
any upper endpoints by their prefix minima. Write $L_j,U_j$ for the
partial sums of the two endpoint lists. All partial sums start
at zero. Define
\begin{align*}
 H_j&=\min(U_j,S-L_n+L_j),\\
 G_j&=\max\left\{
 L_j+\max_{0\le i\le j}(D_i-L_i),\
 U_j+\max_{j\le i\le n}(D_i-U_i)\right\}.
\end{align*}
Let $C$ be the least concave majorant of the points $(j,G_j)$,
$0\le j\le n$. Denote first differences by
$\nabla H_i=H_i-H_{i-1}$ and similarly for $C$.

\begin{theorem}\label{bands}
A Hermitian matrix with the prescribed diagonal and eigenvalue
bands exists precisely when
\[
 \ell_i\le u_i,\qquad L_n\le S\le U_n,\qquad D_j\le H_j
 \quad\text{for all }i,j.
\]
When these hold, the additional constraint
$\operatorname{tr}f(A)=Q$ for a continuous convex function $f$
on $[\ell_n,u_1]$ is feasible precisely when
\[
 \sum_i f(\nabla C_i)\le Q\le\sum_i f(\nabla H_i).
\]
The two spectra work for every such $f$. Both are obtained in
$O(n)$ operations from the ordered lists.
\end{theorem}

\begin{proof}
By the Schur--Horn theorem \cite{Horn}, the partial sums $X_j$ of
a candidate spectrum must be concave, have endpoints $0,S$ and
dominate $D_j$, and these conditions suffice for the diagonal.
A constant diagonal therefore imposes only the trace. Summing
the caps on a prefix and the floors on its complement gives
$X_j\le H_j$. Conversely, start at the floors and spend $S-L_n$
in order, filling each entry to its cap before proceeding.
The resulting list is decreasing and its partial sums are $H_j$.
This proves the first assertion.

Every admissible $X$ dominates $G$ by summing the lower bounds
forward and the upper bounds backward from each $D_i$. Hence
$G\le C\le H$, with common endpoints. Each of the $n+1$ paths
through $D_i$ used to construct $G$ has increments $u_j$ up to
$i$ and $\ell_j$ thereafter. Their pointwise maximum still has
increments in $[\ell_j,u_j]$. On any segment of $C$ between
successive contacts $p<q$ its slope $s$ satisfies
\[
 \ell_{p+1}\le G_{p+1}-G_p\le s\le G_q-G_{q-1}\le u_q .
\]
Monotonicity of the endpoints therefore preserves the bands
throughout that segment. Thus $C$ is admissible and minimal.

Majorization \cite{HLP} gives the two inequalities. Interpolating
linearly between the spectra preserves all linear constraints
and reaches every intermediate cost by continuity. Prefix and
suffix maxima take one pass each. For the upper hull, scan from
left to right, discarding a middle vertex whenever consecutive
slopes increase. Each point enters and leaves the list at most
once. This is the concavification familiar from the majorization
lattice \cite{CV}, here applied after propagating both bands.
\end{proof}

\begin{corollary}\label{ranktest}
Given the diagonal and $Q=\operatorname{tr}(A^2)$, intersect the bands
with $x_i\ge t$ for $i\le k$ to test $x_k\ge t$, or with $x_i\le t$
for $i\ge k$ to test $x_k\le t$. The tests of Theorem~\ref{bands}
with $f(x)=x^2$ give the sharp endpoints by bisection.
If a wall is missing one may use $|x_i|\le\sqrt Q$.
\end{corollary}
\begin{proof}
Ordering makes each intersection equivalent to its stated event.
The feasible spectra form a compact set and each event is monotone
in its threshold.
\end{proof}

\begin{example}
Take diagonal $(0.8,0.6,0.4,0.2)$, $0\le A\le I$ and
$\operatorname{tr}(A^2)=1.25$. With $x_2\le0.5$ the least spectrum
in majorization order is $(0.9,0.5,0.4,0.2)$, with square sum $1.26$.
Thus $x_2>0.5$. In fact $x_2\ge0.7-\sqrt{0.035}$ by the same test,
with equality at the list
$(0.7+\sqrt{0.035},0.7-\sqrt{0.035},0.4,0.2)$.
Indeed on $0.5\le t\le0.6$ the least list for $x_2\le t$
is $(1.4-t,t,0.4,0.2)$. With the two traces alone the displayed
Wolkowicz--Styan lower bound is $0.5-0.25/\sqrt3$.
\end{example}

\section{The spectra at a fixed moment}

The two tests for a single eigenvalue yield more than bounds on
the two endpoints. In particular no gaps can occur between them.

\begin{theorem}\label{connected}
Fix the diagonal, the bands and a feasible value $Q$ for
$\Phi(x)=\sum_i f(x_i)$, where $f$ is continuous and strictly convex.
The space of ordered spectra satisfying all these data is contractible.
Every continuous real function of the ordered spectrum has a closed
interval as its range. In particular every intermediate value of
$x_k$ is attained.
\end{theorem}
\begin{proof}
Let $P$ be the convex polytope of ordered spectra before the last
constraint and put $h=\nabla H$, the greatest element of $P$ in
majorization order. For $x\in P$ other than $h$, the segment
$x+t(h-x)$ is strictly increasing in majorization, since all its
prefix sums are nondecreasing and at least one increases strictly.
Strict convexity gives strict increase of $\Phi$.

When $Q=\Phi(h)$ the space is a singleton. Otherwise, for every
$x$ in the convex body $P_Q=\{x\in P:\Phi(x)\le Q\}$ there is a
unique $t(x)\in[0,1)$ with $\Phi(x+t(x)(h-x))=Q$. It is continuous
by compactness of $[0,1]$ and uniqueness. This defines a retraction
$R$ of $P_Q$ onto its level set, fixing every point of that set.
For $x$ in the level set, $R((1-u)x+u\nabla C)$ contracts the set
to $R(\nabla C)$ as $u$ goes from zero to one. Compactness and
connectedness give the interval assertion.
\end{proof}

For the squared trace moment $\Phi(x)=\|x\|_2^2$, write $v=h-x$.
The retraction uses just the nonnegative root
\[
 t(x)=\frac{\sqrt{\langle x,v\rangle^2+
          \|v\|_2^2(Q-\|x\|_2^2)}-\langle x,v\rangle}{\|v\|_2^2}.
\]
Here $\langle x,v\rangle\ge0$ by summation by parts. Thus two
feasible spectra can be joined at fixed trace and squared trace
by applying one square-root formula along their straight segment.

\section{Eigenvalue bounds without a dimension constraint}
Let $1\ge x_1\ge x_2\ge\cdots\ge0$ be summable, with zeros appended
to finite sequences. Fix $p>1$ and the data
\[
 S=\sum_i x_i>0,\qquad Q=\sum_i x_i^p.
\]
The number of positive entries is free, as for eigenvalues of
a positive trace class contraction of unknown rank.

For $v>0$ write
\[
 B_v(y)=m v^p+(y-mv)^p,\qquad m=\lfloor y/v\rfloor\quad(y\ge0).
\]
For $k\ge1$ and $0<u<1$ define
\[
 A_k(u)=
 \begin{cases}
 B_1(S),&S\le k-1,\\
 k-1+B_u(S-k+1),&S>k-1.
 \end{cases}
\]
For $S\ge ku$ put
\[
 C_k(u)=
 \begin{cases}
 B_1(S),&S\ge k,\\
 m+(u+r)^p+(k-m-1)u^p,&ku\le S<k,
 \end{cases}
\]
where in the second line $m=\lfloor(S-ku)/(1-u)\rfloor$ and
$r=S-ku-m(1-u)$.

\begin{theorem}\label{sharp}
Among sequences with the given feasible data, the following
equivalences hold.
\begin{align*}
 x_k\le u\text{ is possible}
    &\iff Q\le A_k(u),\\
 x_k\ge u\text{ is possible}
    &\iff S\ge ku,\quad Q\le C_k(u),\quad
    \begin{cases}
    Q>ku^p,& S>ku,\\
    Q=ku^p,& S=ku.
    \end{cases}
\end{align*}
Every possible event has a finite witness. The same tests apply
to positive trace class contractions with eigenvalues $x_i$.
\end{theorem}

In particular $Q>A_k(u)$ forces at least $k$ entries strictly
above the threshold. The floor in $B_u$ can make this test strict
even when replacing $B_u(y)$ by $yu^{p-1}$ gives equality.

\section{Proof of the tests}
\begin{proof}
Under $x_k\le u$, fill the first $k-1$ positions up to one and
each successive position up to $u$, stopping when the mass $S$ is
exhausted. The resulting vector maximizes every partial sum,
since the first $j$ positions have the corresponding sum of caps
as an upper bound. Its $p$th moment is $A_k(u)$.

Under $x_k\ge u$ first reserve $u$ in each of the first $k$
positions, then fill in order up to one. For $j<k$ the first $j$
positions can contain at most $\min(j,S-(k-j)u)$, attained by
this vector. For $j\ge k$ it attains $\min(j,S)$. Its $p$th moment
is $C_k(u)$. The maximizing property in both cases follows from
majorization \cite{HLP}. Explicitly, for each $t>0$ the sum
$\sum_i(x_i-t)_+$ is the maximum of the partial sums minus $jt$,
including $j=0$. Integrate against $p(p-1)t^{p-2}\,dt$ on $(0,1)$.

For the first event, split $S$ equally among $N$ positions,
where $N$ is large enough that $S/N\le u$. The moment tends to
zero. For the second event keep the first $k$ entries at $u$ and
split $S-ku$ equally among $N$ further entries. This moment tends
to $ku^p$, which can be attained only if $S=ku$. Pad the maximizing
vector and the chosen small-moment vector with zeros to the same
length. Their line segment preserves order, sum, and the event.
Continuity gives each intermediate moment. A diagonal matrix realizes
every such finite witness.
\end{proof}

\section{Distances to the critical zeros}
Let $\Lambda$ be the completed standard $L$-function of a unitary
cuspidal representation of $\mathrm{GL}_n$ over a number field.
Write $\Xi=\Lambda$ except for a norm twist $|\cdot|^{ib}$ in rank
one, when we multiply by $(s+ib)(s-1+ib)$ to clear its two poles.
We use the order-one continuation and functional equation of the
standard completion \cite{IK}, and the critical-line assertion of
OpenAI \cite[Theorem~1.1]{O}. List its zeros as $1/2+i\gamma$ with
multiplicities. At height $t$ and scale $a>0$ set
\[
 F=\Xi'/\Xi,\qquad S(a)=a\Re F(1/2+a+it),\qquad
 Q(a)=S(a)-\tfrac a2 S'(a).
\]
\begin{corollary}\label{corollary1}
Let $d_k$ be the $k$th smallest $|\gamma-t|$. With $S=S(a)$,
$Q=Q(a)$ and $p=2$ one has
\[
 Q>A_k(u)\quad\Longrightarrow\quad
 d_k<a\sqrt{u^{-1}-1}.
\]
Failure of the feasibility conditions for $x_k\ge u$ in
Theorem~\ref{sharp} gives $d_k>a\sqrt{u^{-1}-1}$.
\end{corollary}
\begin{proof}
Hadamard factorization about $1/2$ gives a constant, a possible
central term and the series of
$(s-1/2-i\gamma)^{-1}+(i\gamma)^{-1}$ over noncentral zeros
for $F$. The constant is purely imaginary since the functional
equation makes $F$ purely imaginary at regular points on the
critical line. Hence
\[
 S(a)=\sum_\gamma\frac{a^2}{a^2+(t-\gamma)^2}.
\]
Local uniform convergence permits differentiation. For each summand
$x$, $x-ax'/2=x^2$. Apply Theorem~\ref{sharp} in decreasing order.
\end{proof}

\begin{example}
Suppose $S=8/5$ and $Q=33/25$. For $k=2$ and $u=14/25$,
$A_2(u)=1+(14/25)^2+(1/25)^2=822/625<825/625$.
Thus $d_2<a\sqrt{11/14}$. The continuous bound
$1+u(S-1)=1.336$ would give no such conclusion.
These data are feasible, for instance with entries
$1,(3+\sqrt7)/10,(3-\sqrt7)/10$.
\end{example}

\section*{Stable realization of spectral paths}
Theorem~\ref{connected} gives paths of spectra. To track a matrix
along many such paths one would like a single choice of realization
that agrees wherever the paths meet. Compare the fixed-diagonal
continuity theorem of Chen and Li (arXiv:2407.00701) and the
fixed-spectrum path lifting theorem in \emph{Path Lifting for the
Schur--Horn Map} (arXiv:2612.03004).

Write $\mathcal H(d,x)$ for the Hermitian matrices with diagonal
$d$ and spectrum $x$. Take both vectors in decreasing order in
$[0,1]^n$, with $d$ majorized by $x$. This normalization includes
projections and allows coincident eigenvalues.

\begin{slateconjecture}
There is an absolute $C$ such that in each dimension one can
choose $H(d,x)\in\mathcal H(d,x)$ simultaneously for all such
pairs with
\[
 \|H(d,x)-H(e,y)\|_F^2
 \le C\bigl(\|d-e\|_1+\|x-y\|_1\bigr).
\]
\end{slateconjecture}

\begin{slatequestion}
What is the least $C_n$ such that for every
$A\in\mathcal H(d,x)$ one can find $B\in\mathcal H(e,y)$ with
$\|A-B\|_F^2\le C_n(\|d-e\|_1+\|x-y\|_1)$? Even at fixed
spectrum this asks for repair of an arbitrary starting matrix
uniformly over the gaps, including the projection case of
prescribed frame norms.
\end{slatequestion}

\begin{slatequestion}
In Theorem~\ref{connected} prescribe both $\sum_i x_i^2$ and
$\sum_i x_i^3$. What is the maximal sum of the rational Betti
numbers of the ordered spectral set as a function of $n$? In
particular, is it polynomially bounded with arbitrary diagonal
and bands? These inequalities cut the ordered moment fibers
studied in the theory of Vandermonde varieties (arXiv:1812.10994).
\end{slatequestion}

\end{document}